\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Characteristics for coset refutations}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Field Characteristics for Short Proofs of Finite Group Coset Contradictions},
  pdfkeywords={proof complexity, polynomial calculus, coset constraints, finite groups, clause exchange}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem*{remark*}{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\hl}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\allowdisplaybreaks[2]
\newcommand{\PCR}{\mathsf{PCR}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\Rad}{\operatorname{Rad}}
\newcommand{\req}{\mathcal P}
\newcommand{\GG}{\mathcal G}
\begin{document}
\title{Field Characteristics for Short Proofs\\[2pt] of Finite Group Coset Contradictions}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\vspace{-2em}
\begin{abstract}
Fix a finite group $G$. Which field characteristics suffice for short
refutations of every inconsistent system of coset constraints over $G$?
We consider polynomial calculus with resolution over a fixed nonempty
list of finite fields. Each field can export a Boolean clause by
refuting its negation, using the input and previous exports.
For the language of all unary and binary cosets, the required characteristics are
exactly the primes $p$ for which a Sylow $p$-subgroup of $G$ is
noncyclic. For all cosets up to any fixed arity at least three,
the required characteristics are exactly the prime divisors of $|G|$. Unary constraints alone require no
particular prime. In the sufficient cases a polynomial-time algorithm
finds proofs with bounded clause width and bounded degree in each
certificate. For each missing required prime we construct linear-size,
bounded-occurrence instances requiring exponential size even with
unrestricted clause exchange and branching on input bits. Both bounds
use the direct one-hot encoding, with no extension variables.
\end{abstract}
\noindent\textbf{Keywords.} Proof complexity, polynomial calculus,
coset constraints, finite groups, clause exchange.

\section{Which primes does a group require?}\label{sec:intro}

Consider the cyclic group of order four and the Klein four group.
Over either group one can check consistency of a system of coset
constraints in polynomial time. But suppose the only available
proof method is polynomial calculus with resolution over $\F_3$.
Every inconsistent binary system on the cyclic group has a short
refutation. On the Klein group there are binary systems of linear
size for which every refutation has exponential size. Allowing ternary
relations makes both groups hard in characteristic three.

Here is the general problem. Fix a finite nonempty list $\GG$ of
finite groups. Each variable $x_i$ has a prescribed domain
$G_i\in\GG$, called its \emph{sort}. A constraint, also called
a \emph{row}, has a set $C$ of coordinates as its scope and requires
\[
             x_C\in aD,\qquad D\le \prod_{i\in C}G_i .
\]
We allow every such left coset, with $1\le |C|\le r$.
Distinct rows may have the same scope. In particular,
unary constraints can restrict a variable to a proper coset,
and binary relations may have proper projections. Empty rows can
also be admitted, as they give immediate contradictions.

For a prime $p$ let $G_p$ be any Sylow $p$-subgroup of $G$. Put
\begin{equation}\label{eq:req}
 \req_r(G)=
 \begin{cases}
 \varnothing & r=1,\\
 \{p:G_p\text{ is noncyclic}\}&r=2,\\
 \{p:p\mid |G|\}&r\ge 3,
 \end{cases}
 \qquad
 \req_r(\GG)=\bigcup_{G\in\GG}\req_r(G).
\end{equation}
The choice of Sylow subgroups does not matter, by conjugacy.
Write $\PCR$ for polynomial calculus with resolution. In our
model, one field may send a clause to the others by refuting its
negation. A flat proof makes a sequence of such exports. A
branching proof may also query input bits, with a refutation
required on each branch. We count the work of every certificate
(Section~\ref{sec:model}).

\begin{theorem}[Characteristic classification]\label{thm:main}
Fix $\GG$, a positive integer $r$ and a nonempty finite list of
finite fields with set of characteristics $S$. Use the direct one-hot
encoding of the complete coset language through arity $r$.
The following are equivalent.
\begin{enumerate}
\item $\req_r(\GG)\subseteq S$.
\item There is a polynomial $P$ such that every inconsistent
instance of input size $N$ has a flat clausal $\PCR$ proof of size
at most $P(N)$.
\item There is a polynomial $P$ such that every inconsistent
instance of input size $N$ has a branching clausal $\PCR$ proof
of size at most $P(N)$.
\end{enumerate}
Under \textup{(i)}, a polynomial-time algorithm constructs flat
proofs with constant maximum export width and constant maximum
degree of every certificate. The constants depend only on the
fixed data. If $p\in\req_r(G)\setminus S$ for a sort $G$, there
are instances using only $G$ with $n$ coordinates, input size
$\Theta(n)$ and bounded occurrence, requiring $\exp(\Omega(n))$
size even in \textup{(iii)}. The same family works for every
fixed list missing $p$.
\end{theorem}

The required set guarantees short proofs for the whole language.
An individual contradiction may need only one of its primes.
An empty entry $\varnothing$ in Table~\ref{tab:groups} means
that any single finite field suffices. The number of exchanges may
grow with the input.

\begin{table}[ht]
\centering
\caption{Required characteristics for all cosets through arity $r$.}
\label{tab:groups}
\begin{tabular}{@{}lccc@{}}
\toprule
Group & $r=1$ & $r=2$ & $r\ge3$\\
\midrule
$C_4$ & $\varnothing$ & $\varnothing$ & $\{2\}$\\
$C_2\times C_2$ & $\varnothing$ & $\{2\}$ & $\{2\}$\\
$S_3$ & $\varnothing$ & $\varnothing$ & $\{2,3\}$\\
$A_5$ & $\varnothing$ & $\{2\}$ & $\{2,3,5\}$\\
\bottomrule
\end{tabular}
\end{table}
\noindent
For $A_5$, for instance, a Sylow $2$-subgroup consists of the
identity and the three double transpositions on four specified
letters. The other Sylow subgroups have prime order.

\subsection{Ideas of the proof}

The positive direction starts with the binary case. A binary coset
with full projections equates two quotient values up to translation.
When a quotient is as large as the largest group in use, this
eliminates a coordinate. Smaller quotients allow a descent in the
group types. The main difficulty arises when several rows constrain
lifts of the same quotient solution. We certify the exact pair
projections of the quotient solution set. Passing to its full
inverse image gives one group $T$ that controls all rows.
For a noncentral abelian kernel, a crossed homomorphism identifies
a coordinate that can be restricted to a proper coset. For a central
kernel, coordinatewise maps preserve the rows and reduce the problem
to smaller groups or to $p$-groups. In the latter case cyclic
$p$-groups admit elementary binary elimination in every characteristic.

For general arity we encode each row by a coordinate taking values
in its direction subgroup. This can introduce a noncyclic Sylow
subgroup even when all the original ones were cyclic. Section~\ref{sec:upper}
shows how to interpret all these coordinates inside bounded-degree
certificates on the original bits.

The lower bound uses flow equations on cubic expanders. A vertex
with three incident edges has two free values. A noncyclic
$p$-group has a quotient isomorphic to $\F_p^2$, so one variable
can store both values. Binary cosets then enforce agreement along
edges. With ternary constraints a subgroup of order $p$ suffices
because we store one value per edge. To handle arbitrarily many
transfers between fields, we restrict all written monomials at once.
A local test for the resulting clause indicators has the same
answer in every characteristic different from $p$.

\subsection{Relation to earlier results}

\hl{Decision and proof systems}
The group operation $(x,y,z)\mapsto xy^{-1}z$ preserves left
cosets coordinatewise. Polynomial-time decision follows from
the Mal'tsev algorithm of Bulatov and Dalmau~\cite{BD}.
On the disjoint union of the sorts, extend the operations to mixed
triples by returning the third entry if the first two agree and
the first entry otherwise. This preserves the two Mal'tsev
identities, and each relation uses a single sort at each position.
Gaysin~\cite{Gay} studies short extended Frege proofs for
Mal'tsev constraints. Peng and Wu~\cite{PW} report bounded-degree
cutting planes refutations for tractable finite-domain templates.
These results concern different proof rules. Atserias and
Ochremiak~\cite{AO} study the effect of constraint language
reductions on proof complexity. Here a reduction must preserve
the ability to certify and reuse public clauses over different
fields, with all costs counted.

\hl{Group lifting}
Goel~\cite{Goel26,GoelX} studies cohomological consistency for
finite solvable groups and further classes. In particular,
\cite[Theorem~2.4]{Goel26} gives bounded-scope Nullstellensatz
ideal membership for fixed multisorted $p$-groups. We include
a proof by polynomial retractions for the native refutations
needed here. Wu and Peng~\cite{WuPeng26} give the bounded-width
cohomological decision theorem for arbitrary finite groups.
Our descent uses their equal-index kernel argument and their
single-coordinate pinning idea, as well as the splitting and
group lifting ideas of Goel. We specify these dependencies at
the corresponding steps. The upper bound below constructs
finite-field derivations of individual clauses. In particular,
the induction must keep binary arity when a cyclic Sylow prime
is unavailable.

\hl{Characteristic and communication}
We use the twin-variable system of~\cite{ABRW}. Buss,
Grigoriev, Impagliazzo and Pitassi~\cite{BIK} established degree
gaps between characteristics. Berkholz and Grohe~\cite{BG} study
group constraints and obstructions involving different moduli.
The clause exchange model and the reduction from branching to
flat proofs come from~\cite{LiD,LiM}. Earlier work constructs
Boolean families with prescribed feasible sets of fields~\cite{LiM}
and compares prescribed orders of exchange~\cite{LiO}.
Here the group and the full language are given in advance.

Our lower bound uses the flow and character arguments
of~\cite{LiW,LiM,LiO}. We give a direct proof to account for
the binary encoding. A single bit can test two incident edge
values at once. We restrict whole stars so that all certificates
remain testable on one connected residual graph. The classification
combines this obstruction with a binary upper bound that needs
no prime whose Sylow subgroups are cyclic in every sort.

\section{Proofs and changes of coordinates}\label{sec:model}

\subsection{Cost and branching}
For coordinate $i$ use one bit $X_{i,a}$ for each $a\in G_i$.
Include the at-least-one clause and all pairwise at-most-one
clauses in this block. A tuple $a_C$ forbidden by a row gives the
clause $\bigvee_{i\in C}\neg X_{i,a_i}$. Write $F$ for this CNF.
The input size $N$ counts bits, clauses and literal occurrences.
We treat clauses as sets. Our input is the direct encoding.
Full rows contribute no clauses. Rows with the same scope may
be intersected by collecting their forbidden tuples. Duplicate
rows can be discarded when constructing auxiliary instances. At fixed arity there are only polynomially many
distinct rows in the number of coordinates.

For each bit $X$ there are two formal variables $X,\bar X$.
Write $z(l)$ for the symbol representing the literal $l$.
A line is a polynomial equated to zero. The Boolean axioms
are $z^2-z$ for each symbol and $X+\bar X-1$ for each bit.
A clause $C$ supplies its falsity monomial
\[
                    P_C=\prod_{l\in C}z(\neg l).
\]
In particular $P_\varnothing=1$. A $\PCR$ proof uses linear
combinations of two earlier lines with field coefficients and
multiplications by one symbol. A refutation derives $1$.
Degree is total degree in the formal variables, with no implicit
multilinearization.

\begin{definition}[Clause certificates]\label{def:cert}
A flat proof is a list of exported clauses ending in the empty
clause. To export $C$, one field must give a $\PCR$ refutation
from the input and earlier clauses together with temporary unit
clauses falsifying every literal of $C$. Only $C$ is exported.
A branching proof is a binary tree. A node can export clauses
in sequence with the additional use of its path units. It inherits
the earlier exports of its ancestors. An internal node queries
an input bit and the children take opposite assignments.
Each leaf exports the empty clause. No new bits can be named.
\end{definition}

Count each tree node, certificate and exported literal, and
all lines and expanded monomial occurrences in the certificates,
including used premises. References to earlier lines in the same
certificate have constant cost. Public width is the maximum export
length. Fixed finite fields have constant coefficient cost.
Writing out all indices, exponents and references changes size
by at most a polynomial in $2+N+s$ for a proof of size $s$,
since each multiplication increases degree by at most one.

\hl{Why only the characteristic matters}
A certificate over a finite extension $K/\F_p$ can be simulated
over $\F_p$ without increasing degree or export width. For each
line $L$, maintain its coefficientwise image $\ell(L)$ for
\emph{every} $\F_p$-linear functional $\ell:K\to\F_p$. A premise
has coefficients in $\F_p$, so its image is just the premise
scaled by $\ell(1)$. Multiplication by a symbol commutes with
each $\ell$. For $a,b\in K$, put $\ell_a(t)=\ell(at)$. Then
\[
        \ell(aL+bM)=\ell_a(L)+\ell_b(M).
\]
Both summands are already available. Thus each output image
takes one addition even when most terms cancel. Its monomials
are a subset of those of the output line. There are just $|K|$
functionals, including one with $\ell(1)=1$, so the final $1$ is
derived at constant-factor cost for fixed $K$. Conversely a
prime-field derivation works over every extension.

The following is the path-clause argument of
\cite[Proposition~2.2]{LiD}, written for the rules above.
\begin{lemma}[Removing branches]\label{lem:flatten}
A branching proof of size $s$ gives a flat proof of size polynomial
in $2+N+s$ over the same fields.
\end{lemma}
\begin{proof}
For a query already fixed on a path, keep the consistent child,
appending its list after the current list, and drop the other
subtree. Repeat until queries are fresh on each path.
Let $B_\alpha$ be the clause falsified by the path assignment
$\alpha$, with one literal per assigned bit. Export $B_\alpha\vee C$
in place of each local $C$, skipping tautologies.
Under the falsifying units of the new target, all path units are
available. For an earlier clause $D$ at path $\beta$, remove the
extra factors of $P_{B_\beta\vee D}$ contributed by literals
of $B_\beta$ outside $D$. Indeed, if $u=1$ is known and $uM=0$
is available, multiply $u-1=0$ by $M$ and subtract. The complement
axiom supplies the required unit form. A skipped clause satisfied
by the path is available by multiplying a zero factor. An intrinsic
tautology follows from the Boolean axioms on its opposite pair
and multiplication. Thus we can replay each certificate.
A leaf produces its path clause. After processing the two children,
their path clauses give opposite units under the parent's path
assignment, certifying its path clause. At the root this yields the
empty clause. The extra work per use is polynomial in the widths
and path lengths, and each node is processed once.
\end{proof}

\subsection{Local consequences and replay}

A table on a bounded number of coordinates is recorded by the
clauses forbidding its excluded tuples. For coordinates read
from others we record the inverse image of the table on the
blocks used to read them.

\begin{lemma}[Finite local inference]\label{lem:local}
On a bounded number of bounded-size blocks, any bounded-degree
polynomial vanishing on all legal assignments satisfying the
given clauses has a bounded-degree, bounded-cost ordinary
$\PCR$ derivation from those clauses and the domain axioms.
This includes a refutation if no assignment survives.
\end{lemma}
\begin{proof}
Replace complements by $1-X$ and reduce powers using
$X^2=X$. Each difference follows by monomial multiples
of the axioms. Modulo these identities the polynomial is the
sum of the Boolean point indicators weighted by its values,
by expanding $1=X+(1-X)$ in each bit. A point
with nonzero value violates some premise, possibly a domain
clause. Its indicator is that clause's falsity monomial
times the other point factors, after complement replacement.
Multiply one symbol at a time and expand linear combinations.
The number of bits, the degrees and the number of distinct
local clauses are bounded.
\end{proof}

\begin{lemma}[Replay under a pin]\label{lem:replay}
Fix the same list of fields for both systems.
Suppose each coordinate of a second system is read by a fixed
table on at most $k$ input blocks. The tables may overlap and
need not be surjective. Under a specified tuple on at most $a$
input blocks, suppose each premise of the second system pulls
back to a consequence of already available clauses on a bounded
number of blocks. Suppose the second system has a flat refutation
of width $b$, degree $D$ and size $s$. For fixed bounds on the
alphabets, premise widths and all the indicated parameters except
$s$, one can certify the exclusion of the specified tuple with
constant width and degree and polynomial cost in $2+N+s$.
An empty pin gives a refutation.
\end{lemma}
\begin{proof}
Let $B$ be the clause excluding the pinned tuple. For a coordinate read by a table
$\rho$ on the block set $U$, replace the indicator of value $v$ by
\[
       \sum_{\substack{t\in\prod_{i\in U}G_i\\ \rho(t)=v}}
                         \prod_{i\in U} X_{i,t_i}.
\]
This is zero for a value outside the image. Replace the
complement by one minus the sum. For each export $C$ of the
second proof enumerate the tuples on the union of its reading
blocks making it false. For every such tuple compatible with
the pin, export its exclusion with $B$ adjoined. There are at most
$kb+a$ blocks per target. If there are no such tuples, no export
is needed at this step.

In the certificate of each new target its falsifying units give
the pin and the indicated tuple. By Lemma~\ref{lem:local} they
imply the substituted temporary units. The substituted Boolean
axioms and input premises also follow locally. For a previously
exported clause, the clauses already recorded exclude all its
false tuples compatible with the pin, so the substituted premise
again follows by the lemma. This includes empty fibers and
repeated use of a block. Use the same field for the replayed
certificate. Multiplication by a symbol becomes multiplication
by its table polynomial, implemented by expanding it and adding
monomial multiples. Substituted lines have degree at most $kD$,
with at most a further $k$ for intermediate products. Take the
maximum of this bound and the fixed degree required by
Lemma~\ref{lem:local} for the local premises and units. Each
original monomial gives a bounded number of terms. The last
empty export gives $B$. If a table is constant, the zero
polynomial may be realized by subtracting a line from itself.
\end{proof}

\hl{Certifying exact projections}
Given the indicated refutation bound for all inconsistent systems
of certain sorts, we can enforce the exact solution projections
of a consistent system of those sorts on all singletons and
pairs. For each absent tuple, pin it by singleton cosets in the
system. The pinned system is inconsistent. Apply
Lemma~\ref{lem:replay} separately for each original block tuple
mapping to that pin. There are polynomially many calls. Later
uses of the resulting exclusions need no assumptions.
This proves existence. A search procedure that requires no
knowledge of the solution set is given in Section~\ref{sec:search}.

\section{Ordinary proofs for primary groups}\label{sec:native}

We give two single-field arguments for coset constraints. For arbitrary
finite $p$-groups the first uses characteristic $p$ to represent
a map onto the solutions of a whole prefix of rows. The second works
over every field when the groups are cyclic and the rows have arity
at most two. For related work on bounded-scope Nullstellensatz
membership for multisorted $p$-group instances see Goel~\cite{Goel26}.
We give the ordinary $\PCR$ derivations directly.

\subsection{From retractions to derivations}

Write $\Omega=\prod_{i=1}^n D_i$ for a product of nonempty sets of
bounded size and $X=(X_{i,a})_{i,a}$ for its one-hot indicators.
Identify $x\in\Omega$ with the legal assignment given by
$X_{i,a}(x)=[x_i=a]$. A retraction onto a nonempty $S\subseteq\Omega$
is a map $R:\Omega\to S$ fixing $S$ pointwise. It has degree at most
$d$ over a field $K$ if there are polynomials $R^*_{i,a}(X)$ over $K$
of total degree at most $d$ representing $[R(x)_i=a]$ on $\Omega$.
Write $R^*$ for this vector of polynomials. Its entries may depend on
all the coordinates.

\hl{Identities on the legal product}
By Lemma~\ref{lem:local} the domain clauses give
\[
 X_{i,a}^2-X_{i,a}=0,\qquad
 X_{i,a}X_{i,b}=0\quad(a\ne b),\qquad
 \sum_{a\in D_i}X_{i,a}-1=0
\]
in some fixed degree $D_0$. If a polynomial $P(X)$ of fixed degree
at most $D$ vanishes on $\Omega$, we can derive $P=0$ in degree at
most $\max(D,D_0)$ and polynomial cost. Indeed, reduce each monomial
by the first two equations until it vanishes or uses at most one
indicator per coordinate. Then eliminate one distinguished indicator
in each block by the sum equation. For each replacement the difference
of the two expressions is a monomial multiple of a displayed relation,
up to a scalar. Multiply that relation one variable at a time and add
the differences. The products have degree at most $D$, and each
original monomial produces boundedly many terms. On each $D_i$ the
constant $1$ and the nondistinguished indicators form a basis of all
functions, so their tensor products are independent on $\Omega$.
The final expression must therefore be the zero polynomial. This
derives $P=0$ without any implicit reduction of proof lines.

\begin{lemma}[Successive intersections]\label{lem:native-intersections}
Let $S_j$ be the set of solutions to the first $j$ rows in an ordering
of $h$ relations of arity at most $r$ on $\Omega$. Suppose every
nonempty $S_j$ admits a retraction over $K$ of degree at most
$d$ for a fixed $d\ge1$.
If $S_h$ is empty, the direct one-hot encoding has an ordinary
$\PCR$ refutation over $K$ of degree at most
$\max(D_0,d^2+rd)$ and cost polynomial in $2+n+h$ for fixed
$d,r$ and alphabet bound.
\end{lemma}

\begin{proof}
For a nonempty prefix with retraction $R$, maintain the equations
$X_u-R^*_u(X)=0$ for all indicator indices $u$. They are trivial
for the identity on $S_0=\Omega$. For any polynomial $g$ of degree
at most a fixed $k\ge 1$ we can now derive
\begin{equation}\label{eq:native-replace}
                 g(X)-g(R^*(X))=0 .
\end{equation}
For a monomial $\prod_{s=1}^m X_{u_s}$ sum over $t=1,\dots,m$ the
products
\[
 \left(\prod_{s<t}R^*_{u_s}\right)
 (X_{u_t}-R^*_{u_t})
 \left(\prod_{s>t}X_{u_s}\right).
\]
Expand each multiplier of a maintained line, multiply by the variables
of each term in succession and take linear combinations. These
products have degree at most $kd$, including for repeated variables.
Constant terms cancel.

Let $f$ be the sum of the tuple monomials forbidden by the next row.
Its value on $\Omega$ is exactly the indicator of failure, and its
equation $f=0$ follows by adding input lines. Equation~\eqref{eq:native-replace}
gives $f(R^*)=0$. If the new prefix has no solution, then
$f(R^*)-1$ vanishes on $\Omega$. The domain derivation above gives
a contradiction.

Otherwise let $Q$ retract onto the new solution set and put
$g_u=X_u-Q_u^*(X)$. On $\Omega$ we have
\[
               g_u(R^*)-g_u(R^*)f(R^*)=0 .
\]
Indeed $R(x)$ satisfies the old prefix. If it passes the next row,
$Q$ fixes it, and if it fails, $f(R^*)$ evaluates to one. Derive this
identity from the domains in degree at most $\max(D_0,d^2+rd)$.
Multiply the line $f(R^*)=0$ by the expanded polynomial $g_u(R^*)$
as above and add to obtain $g_u(R^*)=0$. Applying
\eqref{eq:native-replace} to $g_u$ yields the next maintained line
$g_u(X)=0$.

All polynomials are expanded in the original variables. At fixed
degree there are polynomially many monomials, and each expansion
above involves products of boundedly many such polynomials.
At each of the $h$ stages we reuse the preceding $O(n)$ equations
as lines. In particular the number of stages does not multiply
the degree bound.
\end{proof}

\subsection{Retractions in the native characteristic}

\begin{lemma}[Retraction onto a coset]\label{lem:native-retract}
Fix a prime $p$ and a finite nonempty list of finite $p$-groups.
Let $M$ be the maximum group order and $\ell=\log_p M$.
If $\Omega=\prod_i G_i$ is any product from the list, every left
coset $cH$ in $\Omega$ admits a retraction of degree at most
\[
                   d=1+\big(1+(M-1)(p-1)\big)^\ell
\]
over every field of characteristic $p$.
\end{lemma}

\begin{proof}
For each $i$ take a chain
$G_i=G_{i,0}\ge\cdots\ge G_{i,\ell}=1$ of normal subgroups of $G_i$
with successive factors of order $p$ or $1$. Indeed the class equation
gives a central subgroup of order $p$ in each nontrivial $p$-group.
Lift a chain from its quotient, append the identity and pad by
repetitions. Put
\[
 P_j=\prod_iG_{i,j},\qquad H_j=H\cap P_j,\qquad
 V_j=P_j/P_{j+1}\quad(j<\ell),
\]
also taking $P_\ell=H_\ell=1$. The image $E_j$ of $H_j$ in the
$\F_p$-space $V_j$ is a subspace. Choose a basis $v_{j,k}$ of $E_j$
with lifts $h_{j,k}\in H_j$. Extend the coefficient forms of this
basis to linear forms $\lambda_{j,k}$ on $V_j$, so that
$\sum_k\lambda_{j,k}(v)v_{j,k}=v$ for $v\in E_j$.
Extend the quotient map $P_j\to V_j$ to a map
$\rho_j:\Omega\to V_j$ by using zero on each coordinate outside
its own $G_{i,j}$.

Start at $y_0=c^{-1}x$. For $0\le j<\ell$ use the recursion
\[
 t_{j,k}=\lambda_{j,k}(\rho_j(y_j)),\qquad
 L_j=\prod_k h_{j,k}^{\,t_{j,k}},\qquad y_{j+1}=L_j^{-1}y_j .
\]
Take factors in increasing order of $k$ and use the representatives
$0,\ldots,p-1$ for the exponents. Each $L_j$ lies in $H$ on every
input, whence
\[
              R(x)=xy_\ell^{-1}=cL_0\cdots L_{\ell-1}\in cH .
\]
When $x\in cH$, we start with $y_0\in H$. If $y_j\in H_j$, then
$L_j$ has the same image as $y_j$ in $V_j$, so $y_{j+1}\in H_{j+1}$.
Thus $y_\ell=1$ on $cH$, which proves the retraction property.
No lifting map is required to be a homomorphism.

\hl{Degree of the ordered products}
For any finite $p$-group $G$, the augmentation ideal $J$ of
$\F_p[G]$, the kernel of summing the group basis coefficients,
satisfies $J^{|G|}=0$. This is clear for $G=1$. Otherwise choose a
central element $z$ of order $p$. The kernel of the algebra map to
$\F_p[G/\langle z\rangle]$ is $(z-1)\F_p[G]$, since differences
$gz^a-g$ span the kernel and are multiples of $z-1$. By induction
$J^{|G|/p}$ lies in this ideal. Its $p$th ideal power vanishes by
centrality and $(z-1)^p=z^p-1=0$.

Suppose point indicators of each coordinate of $y_j$ have degree at
most $d_j$ in $X$, starting with $d_0=1$. Each scalar $t_{j,k}$ has
degree at most $d_j$ because the extended quotient tables act one
coordinate at a time and $\lambda_{j,k}$ is linear. For coordinate
$i$ write $h=h_{j,k,i}$ for the corresponding entry of the lift.
The factor $h^{t_{j,k}}$ is represented in $\F_p[G_i]$ with scalar
polynomial coefficients by
\[
         1+\sum_{a=1}^{p-1}
              \big(1-(t_{j,k}-a)^{p-1}\big)(h^a-1).
\]
On legal inputs this equals exactly the indicated group basis element.
Every choice from the sum has algebra coefficient in the augmentation
ideal of $\F_p[G_i]$. In expanding the ordered product, all terms
with at least $M$ such choices are therefore zero, regardless of the
factor order. The surviving group basis coefficients represent the
point indicators of $(L_j)_i$ and have degree at most
$(M-1)(p-1)d_j$. There are at most $n$ basis lifts per layer, hence
only polynomially many choices of fewer than $M$ factors.

Inversion permutes point indicators. The multiplication table for
$(L_j)_i^{-1}(y_j)_i$ expresses each indicator as a sum of products
of two indicators, giving
$d_{j+1}=(1+(M-1)(p-1))d_j$ as a valid bound. The final formula
$R(x)=xy_\ell^{-1}$ adds at most one to $d_\ell$. All coefficients
belong to the prime field. The group algebras served only to construct
the scalar polynomials used in the derivation.
\end{proof}

\begin{theorem}[Native characteristic]\label{thm:native}
For a fixed finite list of finite $p$-group sorts and fixed arity
bound, every inconsistent coset instance in the direct one-hot
encoding has a polynomial-cost, bounded-degree ordinary $\PCR$
refutation over any field of characteristic $p$.
\end{theorem}

\begin{proof}
The inverse image of a row under the scope projection is a coset in
the full product, or empty. If a prefix has a solution $c$, translate
all its inverse images by $c^{-1}$ on the left. Their intersection is
then a subgroup $H$, so that the original prefix has solution set
$cH$. Apply Lemmas~\ref{lem:native-retract}
and~\ref{lem:native-intersections}.
\end{proof}

\subsection{Binary constraints on cyclic groups}

\begin{lemma}[Cyclic primary sorts]\label{lem:cyclic}
For a fixed finite list of cyclic $p$-groups, every inconsistent
instance of unary and binary coset constraints in the direct one-hot
encoding has a polynomial-cost, bounded-degree ordinary $\PCR$
refutation over every field. The rows may have proper projections.
\end{lemma}

\begin{proof}
Merge rows on equal scopes by intersection. To eliminate a coordinate
$i$, keep the rows avoiding $i$. For each single row containing $i$
and each pair of such rows, impose on the remaining coordinates of
their combined scope the projection of their simultaneous solutions
after deleting $i$. This uses at most three coordinates and produces
rows of arity at most two. Inverse images under scope projections,
intersections and projections preserve the class of cosets together
with the empty set. Merge equal scopes again.

To check exactness, fix an assignment satisfying the new rows.
For each old row containing $i$, the possible values at $i$ form
a nonempty fiber by the single-row projection. Each fiber is a coset
in $G_i$ since fixing the other coordinates means intersecting
with a coset and then projecting. The pair projections say these cosets
meet pairwise. The subgroups of a cyclic $p$-group form a chain.
Intersecting cosets of nested subgroups are nested, as is seen by
translating by a common point. A smallest fiber therefore lies in
every fiber, and any of its values extends the assignment. If there
are no incident rows any value works. The converse follows by
projection, so an inconsistent instance must produce an empty row
by the end of elimination.

Each merge of two rows and each projection above gives the forbidden
tuples of its output as local consequences of its inputs. Derive them
by Lemma~\ref{lem:local}, keeping earlier lines available. An empty
row gives a local contradiction, also for the empty scope. After
merging, at most one row per unary or binary scope remains, so each
elimination considers $O((1+n)^2)$ incident pairs. This gives
polynomial cost, including the initial merges, and the degree bound
depends only on the fixed sorts.
\end{proof}
\section{Binary descent and the common group of lifts}\label{sec:binary}

\begin{theorem}[Binary upper bound]\label{thm:binary}
For the finite sort list $\GG$, suppose $S$ contains every prime
having a noncyclic Sylow subgroup in at least one sort.
Every inconsistent instance of unary and binary cosets admits a
polynomial-size flat proof with bounded width and bounded
certificate degree.
\end{theorem}

We prove the theorem over the next two sections. We use the
following elementary facts throughout. A nonempty intersection
of left cosets is a left coset, by translating a common point to
the identity. Images and nonempty inverse images under group
homomorphisms are cosets. Consequently joining tables on common
coordinates and projecting again gives a coset or the empty set.
An empty table can be refuted by Lemma~\ref{lem:local}.

\subsection{The induction and unary reductions}

Close the finite list under subgroups and quotients up to
isomorphism. No new required prime appears. A Sylow $p$-subgroup
of a subgroup is contained in a Sylow $p$-subgroup of the original
group, and a surjection sends a Sylow $p$-subgroup onto one,
by comparing the $p$-parts of the orders. Cyclicity passes to
subgroups and images.

Order the resulting types by group order, breaking ties arbitrarily.
Induct on prefixes of this list, always for arity at most two.
Trivial sorts are immediate. Write $G$ for the last type of the
current prefix, and call its coordinates marked. All other sorts
are earlier. If no coordinate is marked we are done by induction.
At this level we also allow steps that strictly decrease
\[
                        \sum_i |G_i|
\]
without adding coordinates. We distinguish these steps from a
call on an earlier prefix, which may have more coordinates.

Merge tables on the same scope by intersection. If any unary
projection of a row is a proper coset $aU$, certify its exclusions
using that row, restrict the coordinate and relabel by $a^{-1}$.
Here and below relabellings extend arbitrarily outside the
certified domain. Intersect all affected rows with the restriction
and translate. This preserves satisfiability, and each updated
table is justified locally. Every such step reduces the displayed
sum. Thus we may assume that all unary projections are full.

For a binary row with full projections there is a common quotient
$V$ and surjections $f_i:G_i\to V$, $f_j:G_j\to V$ such that
the row is
\begin{equation}\label{eq:goursat}
           f_i(a_i^{-1}x_i)=f_j(a_j^{-1}x_j).
\end{equation}
Indeed, translate the row by $(a_i,a_j)^{-1}$ to a subdirect
subgroup $D$. The elements $g$ with $(g,1)\in D$ form a normal
subgroup on the first side, and likewise on the second side.
A pair in $D$ matches the two resulting quotient classes
bijectively and multiplicatively, giving~\eqref{eq:goursat}.
If the row meets a marked coordinate and $|V|=|G|$, both maps
are isomorphisms. Eliminate a marked coordinate using this
bijection, joining the row to each incident row and projecting
out the eliminated coordinate. The new rows have arity at most
two. They give exact reconstruction since all the local witnesses
for the removed value must agree. Each inference uses at most
three coordinates. Restart after any such operation.

Choose a minimal nontrivial normal subgroup $A$ of $G$.
If it is abelian, it is elementary abelian of some prime
exponent $p$, by considering its characteristic primary
subgroups and the elements killed by $p$. We first dispose
of the other case.

\subsection{A nonabelian minimal normal subgroup}

\begin{lemma}[Splitting a nonabelian kernel]\label{lem:split}
If $A$ is nonabelian, after the preceding reductions we can
transfer the instance to earlier sorts using only binary and
unary rows. All new coordinates can be read from single current
coordinates.
\end{lemma}
\begin{proof}
Put $J=C_G(A)$. Since $Z(A)$ is characteristic in $A$ and
$A$ is nonabelian, minimality gives $A\cap J=1$.
If $J=1$, consider a marked side of~\eqref{eq:goursat}.
Its kernel $U$ is nontrivial since $|V|<|G|$. If $A\cap U=1$,
then $[A,U]\le A\cap U$ forces $U\le J$, a contradiction.
Thus $A\le U$ by minimality. Replace each marked coordinate
by its quotient modulo $A$. All rows factor through these
quotients and every lift of a reduced solution works.

If $J\ne1$, replace each marked value $x_i$ by
$(x_iA,x_iJ)$ in two earlier sorts, imposing their joint image
as a binary subgroup. The image determines $x_i$ uniquely.
One must still express each old row by binary constraints.
For a row meeting a marked sort use one further coordinate
$y$ of sort $V$, read as the left side of~\eqref{eq:goursat}.
Require each side to agree with $y$. At an unmarked side this
is one binary coset. At a marked side impose the two equalities
\[
 \begin{aligned}
 f_i(a_i^{-1}x_i) f_i(A)&= y f_i(A),\\
 f_i(a_i^{-1}x_i) f_i(J)&= y f_i(J).
 \end{aligned}
\]
They involve respectively $x_iA$ and $x_iJ$, each paired with
$y$, and are translated equalities of homomorphic images.
By minimality $f_i(A)$ is trivial or isomorphic to $A$.
As $f_i(J)$ centralizes it, their intersection is trivial.
The two comparisons therefore force equality in $V$ itself.
The reduced instance has an exact lift and the new tables
pull back to local consequences. There are at most two new
coordinates per marked coordinate and one per affected row.
All new types are earlier. This proves the claim.
\end{proof}

Splitting into two quotients is familiar from the consistency
arguments of~\cite{GoelX,WuPeng26}. The two comparisons above
keep the induction binary, which matters for the prime set
in~\eqref{eq:req}.

\subsection{Abelian kernels and exact pair projections}\label{sec:T}

Suppose now that $A$ is elementary abelian of exponent $p$.
At marked coordinates put $A_i=A$ and at other coordinates
put $A_i=1$. Write $q_i:G_i\to Q_i=G_i/A_i$ and $q=\prod_iq_i$.
Project each row to the $Q_i$. Every sort is earlier. If this
system is inconsistent, replay its refutation by
Lemma~\ref{lem:replay}. Otherwise translate the original domains
on the left by the inverse of any lift of a quotient solution.
The quotient solution set now contains $1$ and is a subgroup
$H\le\prod_iQ_i$.

Add full tables on missing singletons and pairs. On each such
scope $C$, including scopes already present, certify the exact
projection $H_C$ by the pinning argument in Section~\ref{sec:model}.
Intersect the row with $q_C^{-1}(H_C)$, where $q_C=\prod_{i\in C}q_i$.
This changes no solution. Each refined row has image exactly
$H_C$, since its former image contained $H_C$. Restart the
unary or bijection reductions if applicable. Otherwise $H$
projects onto every $Q_i$, and the refined rows have the form
\begin{equation}\label{eq:row}
 R_C=z_CD_C,\qquad z_C\in A_C=\prod_{i\in C}A_i,\qquad
 q_C(D_C)=H_C .
\end{equation}
Indeed $1\in H_C$ gives a representative in $A_C$.

We need to extend a tuple on a pair of coordinates, even
when no original constraint had that scope. Define the group of
all lifts and its projections by
\begin{equation}\label{eq:T}
 T=q^{-1}(H)\le\prod_iG_i,\qquad
 T_C=\pi_C(T)=q_C^{-1}(H_C)=A_CD_C ,
\end{equation}
where $\pi_C$ denotes projection. The middle equality follows by
extending each local quotient tuple to $H$ and lifting the
remaining coordinates arbitrarily. Thus $T$ is subdirect.
Its members are precisely the lifts of quotient solutions. All
solutions belong to $T$, but the lifts need not themselves solve
the instance. What is known locally is that every tuple of $R_C$
extends to a member of $T$, and that every pair table $T_{\{i,j\}}$
is certified. This last fact is used even for pairs absent from
the initial input.

\section{Lifting through an abelian kernel}\label{sec:lift}

We keep~\eqref{eq:row}--\eqref{eq:T}. The noncentral case will
produce a proper coset containing every possible value at one
coordinate, with actual certificates of the exclusions. In the
central case we will instead map every row into itself by a
coordinatewise retraction. That operation need not imply that
an original solution already lies in the smaller domains.

\subsection{A noncentral kernel}

Assume $A\not\le Z(G)$. Use additive notation in the $A_i$.
Conjugation makes each marked $A_i$ a simple $\F_p[T]$-module,
since $T$ projects onto $G$ there and $A$ is minimal normal.
The action kernels
\[
                  N_i=\{t\in T:t_i\in C_G(A)\}
\]
all have index $[G:C_G(A)]$. Write $N_*=\bigcap_i N_i$, taking
the intersection over marked coordinates. We use the following
argument of Wu and Peng~\cite[Lemma~3.1]{WuPeng26}.

\begin{lemma}[Equal-index intersection]\label{lem:eqindex}
Suppose $L$ is a simple $\F_p[T]$-module with action kernel
$N_u$ from this list. If $b:T\to L$ satisfies
$b(xy)=b(x)+x\cdot b(y)$, then $b(N_u)=b(N_*)$.
\end{lemma}
\begin{proof}
For a normal subgroup $P\le N_u$ of $T$, the restriction of
$b$ to $P$ is additive and $b(gxg^{-1})=g\cdot b(x)$ for $x\in P$.
Thus $b(P)$ is zero or $L$. Suppose it is $L$ and $N_i\ne N_u$.
Equal indices give $N_i\not\subseteq N_u$, so the span of
$(a-1)v$ for $a\in N_i$ and $v\in L$ is a nonzero submodule,
hence all of $L$. These vectors are the images of
$axa^{-1}x^{-1}\in P\cap N_i$ for $x\in P$ with $b(x)=v$.
It follows that $b(P\cap N_i)=b(P)$. The equality also holds if
$b(P)=0$ or $N_i=N_u$. Start at $P=N_u$ and intersect successively.
\end{proof}

\hl{A crossed homomorphism on the full group of lifts}
Put $B_C=A_C\cap D_C$. Conjugation by $D_C$ preserves $B_C$,
and $A_C$ is abelian. Thus $A_C/B_C$ is a $T$-module via $T_C$.
Define
\[
 W=\bigoplus_C A_C/B_C,\qquad z=(z_C+B_C)_C,\qquad
 f:T\longrightarrow W,\qquad f_C(x)=a+B_C\ \text{if }x_C=a d
\]
with $a\in A_C$ and $d\in D_C$. The decomposition exists by
\eqref{eq:T} and any two such $a$ agree modulo $B_C$.
Multiplying the decompositions for $x_C$ and $y_C$ gives
\begin{equation}\label{eq:cross}
        f(xy)=f(x)+x\cdot f(y),\qquad
        x\text{ is a solution}\ \Longleftrightarrow\
        x\in T\ \text{and}\ f(x)=z .
\end{equation}
Working in $T$ allows this formula without choosing a splitting
of any extension.

\begin{lemma}[Reduction by one coordinate]\label{lem:cut}
In the noncentral case, an inconsistent instance can be refuted
or a proper unary coset can be certified at a marked coordinate
using local inferences and calls on earlier binary sorts.
\end{lemma}
\begin{proof}
The subgroup $N_*$ acts trivially on $W$. Thus $f(N_*)$ is a
submodule by the additive and conjugation identities in the
previous proof. By inconsistency $z\notin f(N_*)$.
The quotient $W/f(N_*)$ is a sum of images of the simple
incidence modules $A_i$ in the various $A_C$. Each image is
simple or zero. Starting from zero, add an image whenever
it is not contained in the sum so far. Its intersection with
that sum is then zero by simplicity. This gives a direct sum
decomposition of the quotient. Hence there is a simple quotient
$\lambda:W\to L$ killing $f(N_*)$ with $\lambda(z)\ne0$.
This step only uses the given sum of simple modules, in any
characteristic.

Some incidence copy of $A_u$ maps isomorphically to $L$.
Put $I=\{i\text{ marked}: N_i=N_u\}$. Every incidence outside
$I$ maps to zero, since isomorphic modules have the same action
kernel. By Lemma~\ref{lem:eqindex}, $b=\lambda f$ vanishes on
$N_u$. It therefore factors through the single coordinate
$x_u\in G$, as does the action on $L$. Write $b_u:G\to L$
for the induced crossed homomorphism. A solution must satisfy
\[
                   x_u\in Z=\{g\in G:b_u(g)=\lambda(z)\}.
\]
This excludes the identity. Moreover $Z$ is empty or a left
coset of the subgroup $b_u^{-1}(0)$, by the crossed identity.

We show how to certify \emph{all} the missing values. Fix
$g\notin Z$ and choose $t\in T$ with $t_u=g$. For any $x\in T$
with $x_u=g$ we have $t^{-1}x\in N_u$. Hence, under this pin,
\begin{equation}\label{eq:centralizer}
                 x_i\in t_i C_G(A)\quad(i\in I).
\end{equation}
These are local consequences of the certified pairs of $T$
with $u$, because every pair in the table extends to $T$.
At $u$ use the pin itself. The centralizer is proper.

At $I$ keep full group values restricted as in
\eqref{eq:centralizer} and relabel by left translation. Keep
the pin at $u$. At other marked coordinates keep only $Q_i$.
Retain the unmarked coordinates. For each row, restrict its
entries by these domain conditions and project as indicated.
This gives a binary system of earlier types. Its tables follow
locally under the pin, using the coordinate $u$ as well as
the row when needed.

Suppose the smaller system has a solution. Undo translations
and choose arbitrary lifts of the discarded entries to obtain
$x$. Its quotient satisfies all quotient rows, so $x\in T$.
On each scope $C$ the smaller solution has a witness $w_C\in R_C$
with the same quotient as $x_C$ and with identical entries on
$I\cap C$. Put $\delta_C=x_C w_C^{-1}\in A_C$. It is supported outside
$I$. Writing $w_C=z_Cd_C$ with $d_C\in D_C$ gives
\[
       x_C=(\delta_C+z_C)d_C,\qquad
       f_C(x)-(z_C+B_C)=\delta_C+B_C .
\]
Only the two factors in $A_C$ were combined. Every incidence
outside $I$ maps to zero under $\lambda$, so $b_u(g)=\lambda(z)$,
a contradiction.
The local witnesses need not agree on discarded entries.

Replay the smaller refutation under the pin by
Lemma~\ref{lem:replay}. Repeat for every excluded $g$.
An empty $Z$ yields a local contradiction. Otherwise absorb the
entire proper coset $Z$ by unary reduction.
\end{proof}

This is the single-coordinate reduction of~\cite[Proposition~3.3]{WuPeng26}
adapted to clause certificates. The use of every excluded value
matters. Removing just the identity could leave a set that is
not a coset.

\subsection{A central kernel}

Now $A\le Z(G)$. In~\eqref{eq:T}, $D_C$ is normal in $T_C$ and
$T_C/D_C$ is an abelian $p$-group, being an image of $A_C$.
In particular
\begin{equation}\label{eq:derived}
                 \pi_C(T')\le D_C .
\end{equation}
Since $z_C$ is central, left multiplication by this projection
preserves $R_C$. We look for single-coordinate tables
$\theta_i:G_i\to G'_i\le G_i$ fixing $G'_i$ pointwise and satisfying
\begin{equation}\label{eq:retract}
             \theta_C(R_C)=R_C\cap\prod_{i\in C}G'_i .
\end{equation}
Then the restricted rows are nonempty cosets. A solution maps
to a restricted solution, and a restricted solution is already
an original one. For replay the pullback of each restricted row
is justified on its own scope.

\begin{lemma}[Solvable group of lifts]\label{lem:hall}
If $T$ is solvable, \eqref{eq:retract} holds with $G'_i$ Sylow
$p$-subgroups of $G_i$.
\end{lemma}
\begin{proof}
Choose a Sylow $p$-subgroup $P$ and a Hall $p'$-subgroup $K$
of $T$, the latter by Hall's theorem for finite solvable groups.
Then $T=PK$ by the order formula. In every coordinate we have
a unique factorization $G_i=P_i K_i$, where $P_i=\pi_iP$ and
$K_i=\pi_iK$, since the images have coprime orders and $T$
is subdirect. Define $\theta_i(uv)=u$ for $u\in P_i$, $v\in K_i$.
For any tuple in $R_C$ take an extension $x=ab\in T$ with
$a\in P$, $b\in K$. We have $b_C\in D_C$ because $T_C/D_C$
is a $p$-group. The image tuple $a_C=x_C b_C^{-1}$ remains
in $R_C$. Every tuple in the intersection is fixed, proving
\eqref{eq:retract}.
\end{proof}

For completeness, the Hall existence statement here follows
by induction on the order of $T$. For $T\ne1$, quotient by a
minimal nontrivial normal subgroup $V$, elementary abelian by
solvability. Let $U$ be the inverse image of a Hall $p'$-subgroup
of $T/V$. If $p\nmid |V|$, $U$ itself works. Otherwise put
$B=U/V$ and choose a section $s:B\to U$ sending $1$ to $1$.
In additive notation for $V$, write
$c(a,b)=s(a)s(b)s(ab)^{-1}\in V$. Associativity gives
\[
 c(a,b)+c(ab,d)=a\cdot c(b,d)+c(a,bd),
\]
where $B$ acts by conjugation. Average over $d\in B$ in $V$,
which is possible since $p\nmid |B|$. For
$e(a)=|B|^{-1}\sum_d c(a,d)$ this yields
$c(a,b)=e(a)+a\cdot e(b)-e(ab)$. Thus $a\mapsto(-e(a))s(a)$
is a homomorphic section whose image is the desired subgroup.

Lemma~\ref{lem:hall} uses the Hall decomposition as in the solvable lifting
argument of~\cite{Goel26}. Taking both subgroups in $T$ makes
their projections compatible on all rows at once.

\begin{lemma}[A proper retraction in the nonsolvable case]\label{lem:rad}
If $T$ is nonsolvable, \eqref{eq:retract} holds with at least
one proper $G'_i$.
\end{lemma}
\begin{proof}
Let $\Rad(U)$ denote the largest solvable normal subgroup of a
finite group $U$. Put $\bar T=T/\Rad(T)$ and
$\bar G_i=G_i/\Rad(G_i)$. The induced surjections
$\phi_i:\bar T\to\bar G_i$ have kernels with trivial intersection.
Indeed the image of $\Rad(T)$ is solvable normal in each $G_i$,
and the subgroup of $T$ mapping into $\prod_i\Rad(G_i)$ is
itself solvable normal. Write $q_i^*:G_i\to\bar G_i$.

Take a minimal nontrivial normal subgroup $L$ of $\bar T$.
It is nonabelian since the quotient has trivial solvable radical,
and it is perfect since its commutator subgroup is nontrivial
and characteristic. Call $i$ visible if $\phi_i(L)\ne1$.
At least one coordinate is visible, and at each such coordinate
$\phi_i$ is injective on $L$, by minimality.
Choose a Sylow subgroup $P$ of $L$ that is not normal in $L$.
Such a subgroup exists since otherwise $L$ would be the direct
product of its Sylow subgroups and hence solvable. Define
\[
          G'_i=(q_i^*)^{-1}\bigl(N_{\bar G_i}(\phi_i(P))\bigr).
\]
At each visible coordinate this is proper, by injectivity on $L$.

Let $M$ be the stable term of the derived series of the inverse
image of $L$ in $T$. Then $M\le T'$ is perfect and still maps
onto $L$. At an invisible coordinate its image is contained in
$\Rad(G_i)$, so is trivial. For each automorphism $\alpha$ of
$L$ induced by conjugation in $\bar T$, choose $v_\alpha\in L$
with $v_\alpha\alpha(P)v_\alpha^{-1}=P$ by Sylow conjugacy.
Choose a lift $m_\alpha\in M$ of $v_\alpha$. Choose $v_\alpha=1$ and $m_\alpha=1$
whenever $\alpha(P)=P$.

For $x\in T$ let $\alpha_x$ be conjugation by its image on $L$.
Set
\[
                 \theta_i(x_i)=\pi_i(m_{\alpha_x})\,x_i .
\]
This depends only on $x_i$. At an invisible coordinate the
correction is trivial. At a visible one, conjugation by
$q_i^*(x_i)$ on $\phi_i(L)$ determines $\alpha_x$ via the
injection on $L$. Subdirectness defines the table everywhere.
The corrected element normalizes $\phi_i(P)$ modulo $\Rad(G_i)$
and the correction is trivial for $x_i\in G'_i$.
For each tuple of $R_C$, extend it to some $x\in T$.
The image tuple is $\pi_C(m_{\alpha_x})x_C\in R_C$ by
\eqref{eq:derived}. Pointwise fixation gives the reverse inclusion
in~\eqref{eq:retract}.
\end{proof}

For perfect lifts and centralizers, compare
\cite[Corollary~4.5]{GoelX} and~\cite{WuPeng26}. Here the normalizer supplies a table on
each coordinate. Its pullback can be checked by a local certificate
even when the table is not a homomorphism.

\subsection{Completion of the binary induction}

\begin{proof}[Proof of Theorem~\ref{thm:binary}]
Apply the reductions of Section~\ref{sec:binary}.
Lemma~\ref{lem:split} ends the nonabelian case by an earlier
prefix call. For an abelian kernel we impose the certified
quotient projections. Lemma~\ref{lem:cut} handles the noncentral
case by a contradiction or a strict unary reduction. For
a central kernel, Lemma~\ref{lem:rad} decreases the sum of the
domain orders when $T$ is nonsolvable. In the remaining case
use Lemma~\ref{lem:hall}. If $p\in S$, use
Theorem~\ref{thm:native} on the resulting $p$-groups. If
$p\notin S$, all those groups are cyclic by the hypothesis on $S$ and
preservation of Sylow cyclicity under subquotients, so Lemma~\ref{lem:cyclic}
applies in any available field. Replay the resulting refutation
using the coordinate tables. The binary argument never needs
an upper bound for higher arity.

\hl{Cost of repeated reductions}
The degree and width bounds require some care when lifting
several proofs back to the original variables.
We maintain two facts at each restart. The current instance is
inconsistent, and each current row is available on the input blocks
of this prefix through its certified inverse image. These statements
are separate because a reading table need not be surjective.
Within a prefix, each surviving coordinate is read from one
distinct block of its input. Unary translations and
retractions compose as single tables. After bijection elimination
the surviving coordinate keeps its block, and the new rows follow
by a local join on at most three blocks. Record the inverse
images of \emph{current} rows by fresh exclusions on these
blocks, using the old exclusions as available clauses. For
\eqref{eq:retract} this records the preimage under $\theta$,
without asserting that the input coordinate belongs to $G'_i$.
All local inferences use Lemma~\ref{lem:local} under the
falsifying units of each exclusion.

Each restart decreases the sum of the group orders, initially
$O(n)$ for $n$ coordinates. There are $O((1+n)^2)$ current
tables after consolidation. Each stage uses polynomially many
earlier-prefix calls of polynomial input length, including calls
under pins on at most two coordinates. Read their coordinates
directly from the blocks at the start of the prefix. For example
the comparison coordinate in Lemma~\ref{lem:split} uses just one
of the two blocks. In Lemma~\ref{lem:cut}, if the current anchor $u$ is read by
$\rho_u$ and we exclude $g$, replay separately for each original
value $a$ with $\rho_u(a)=g$. The pin supplies the anchor block
in the local inference. For a pair of pins use the product of
the two fibers. An empty fiber requires no export. These are
bounded enumerations, so Lemma~\ref{lem:replay} adds at most two
guard blocks to an earlier-prefix export. Its degree bound depends only on the
preceding bounds and fixed tables. Iterations at the same level
use the recorded clauses afresh and do not replay their proofs.
Only strict prefix decreases nest such replays, and the number
of types is fixed. Thus size is polynomial and both degree and
width remain bounded.
\end{proof}

\section{All arities and proof search}\label{sec:upper}

For $r=1$, intersect the tables on each coordinate. An empty
intersection is necessary for inconsistency and has a local
refutation in any field. Theorem~\ref{thm:binary} treats $r=2$.

\begin{proposition}[Reduction by row witnesses]\label{prop:high}
If $r\ge3$ and $S$ contains all prime divisors of the sort
orders, the same bounded-width, bounded-degree conclusion holds.
\end{proposition}
\begin{proof}
An empty row is refuted locally. Index the remaining rows by
$j$, writing $R_j=a^{(j)}D_j$ on scope $C_j$. Introduce one
coordinate $y_j$ of sort $D_j$ per row in a second instance,
even when two rows have the same scope. Use the binary constraints
\[
            x_i=a^{(j)}_i\pi_i(y_j)\qquad(i\in C_j).
\]
Each relation is a left coset of the graph of a homomorphism.
An original solution has a unique extension, with
$y_j=(a^{(j)})^{-1}x_{C_j}$. Conversely the binary equalities
place $x_{C_j}$ in $R_j$ for each $j$. All new sorts are subgroups
of products of at most $r$ fixed sorts. There are only finitely
many up to isomorphism and every prime dividing their orders is
in $S$. Apply Theorem~\ref{thm:binary} to this fixed expanded list.

Read $y_j$ by the indicated formula when $x_{C_j}\in R_j$ and
as $1_{D_j}$ otherwise. Each new premise pulls back to a local
consequence of its own row. Lemma~\ref{lem:replay} with $k=r$
eliminates the witness coordinates from the proof. The expanded
instance has polynomial length. No extension variable occurs
in the replay.
\end{proof}

The change of sort is essential to the prime accounting.
Even for $G=C_p$, a ternary equation with nonzero coefficients
has direction subgroup $C_p^2$. Applying this reduction before
proving the binary case could lose the sharper binary bound.

\subsection{Finding a transcript}\label{sec:search}

For fixed width and degree bounds $b,D$, enumerate all
nontautological clauses of width at most $b$, including the
empty clause. For each candidate and each field, test degree-$D$
refutability from the available premises and the falsifying units.
Keep the linear span of available lines of degree at most $D$.
At every step intersect it with the space of degree at most
$D-1$, multiply a basis of that intersection by each symbol,
and enlarge the span. Initially take only the allowed premise
lines, including the axioms, of degree at most $D$.
This computation in polynomial dimension stabilizes after
polynomially many increases. The intersection step accounts
for cancellations of highest-degree terms before multiplication.
Induction on lines shows that the resulting space consists
exactly of the degree-$D$ consequences, meaning consequences
derivable with that degree bound. Gaussian elimination with
recorded operations gives an explicit polynomial-cost derivation
of $1$ whenever it belongs to the span.

Publish each successful new clause and repeat until no clause
is added or the empty clause is obtained. A tautological
premise of width at most $D$ can always be derived within that
bound, using $X\bar X=X(X+\bar X-1)-(X^2-X)$ and multiplying
by its remaining factors. Wider premises cannot occur as
degree-$D$ lines. Thus tautological exports can be dropped.
There are polynomially
many candidates. Monotonicity and induction along any successful
transcript show that this procedure finds a refutation whenever
one with the stated bounds exists. The constants from the upper
proof suffice. Alternatively first test consistency by~\cite{BD}. On an
inconsistent input try $b=D=1,2,\ldots$, stopping at the first
success. For the fixed data of the
upper bound this uses only a constant number of trials.
In particular the proof search need not construct $T$, enumerate
its elements, or be given any of the structural choices in the
descent.

\section{A missing characteristic forces exponential size}\label{sec:lower}

\begin{theorem}[Necessity on direct inputs]\label{thm:lower}
Fix a finite group $G$, an arity bound $r$ and a prime $p$.
Suppose that either
\begin{enumerate}
\item $r\ge 3$ and $p\mid |G|$, or
\item $r=2$ and a Sylow $p$-subgroup of $G$ is noncyclic.
\end{enumerate}
There is a family of inconsistent bounded-occurrence coset instances
on $G$ of arity at most $r$ with $n$ coordinates, $n\to\infty$,
whose direct one-hot formulas have size $\Theta(n)$.
For every fixed nonempty finite list of finite fields omitting
characteristic $p$, every flat clausal $\PCR$ proof of these formulas
has size $\exp(\Omega(n))$. The bound allows arbitrary certificate
degree, export width and number of exchanges.
\end{theorem}

For a general approach to transporting lower bounds through
overlapping local interpretations, see~\cite[Theorem~5.2]{LiW}.
Here we work directly with the written proof monomials.
The same cubic graphs will serve both cases. A vertex equation on
three edges leaves two freely chosen values. In the binary case
one group coordinate stores these two values in a quotient, and an
edge constraint compares the values reported by its endpoints.
This changes the meaning of a Boolean proof symbol from a test on
one edge to a test on a vertex star. We first construct the graphs
and the two presentations. We then restrict the edge values once
for the whole proof and give a zero test that all the fields share
on the surviving clause indicators.

\subsection{Cubic graphs and the two presentations}

Take a family of simple $D$-regular expanders $X$ of unbounded
order, for a fixed $D\ge 3$, with edge expansion $h_0>0$
\cite{HLW}. Thus every vertex set of size at most half the order
has at least $h_0$ times its size in edges leaving it.
Replace each vertex $a$ by a cycle $B_a$ of length
$2D$. For every edge $ab$ put two edges between $B_a$ and $B_b$,
using each cycle vertex exactly once as an endpoint of an
intercycle edge. The resulting graph $Y$ is simple and cubic.
Put $m=|V(Y)|$.

\begin{lemma}[Cubic expansion and deletion]\label{lem:lower-cubic}
The graphs $Y$ have uniform edge expansion $h>0$.
If $I$ contains at most one vertex per cycle and the cycles it
meets correspond to an independent set in $X$, then the vertices
of $I$ have pairwise disjoint incident edge sets and $Y-I$ is
connected.
\end{lemma}
\begin{proof}
For $U\subseteq V(Y)$ with $|U|\le m/2$ let $a$ count the cycles
contained in $U$ and $b$ those meeting both sides of the cut.
Writing $k$ for the number of cut edges, we have $b\le k$.
At most half the cycles are contained in $U$. Of the at least
$h_0a$ base edges leaving their base vertices, at most $Db$ end
at split cycles. Each remaining one contributes two cut edges.
Thus $h_0a\le Db+k/2$ and $|U|\le 2D(a+b)=O(k)$.
For the deletion assertion, no two removed vertices are adjacent.
Each cycle remains nonempty and connected. Of the two links for
any base edge, at most one is lost, since deletions occur at
most at one end and the links have distinct endpoints there.
\end{proof}

Orient the edges of $Y$ and let $A$ be its incidence matrix over
$\F_p$, with opposite signs at the two endpoints of every edge.
Choose $b\in\F_p^{V(Y)}$ with $\sum_v b_v=1$. The system
\[
                 At=b,\qquad t\in\F_p^{E(Y)}
\]
is inconsistent by summation. Write $S_v$ for the three edges at
$v$ and $L_v$ for the set of triples on $S_v$ satisfying its row.
Fix an ordering of each $S_v$. The first two entries give an
affine parametrization $T_v\colon\F_p^2\to L_v$, with the last
entry determined by the equation. For $e\in S_v$ denote the
corresponding entry of $T_v$ by $T_{v,e}$.

For each presentation we specify a total evaluation of the direct
bits on \emph{all} edge assignments $t$. The indicator of a group
value is evaluated by testing equality with the chosen coordinate
value, and a formal complement takes the complementary value.
We will use the following two properties.
\begin{enumerate}
\item Each nonconstant symbol has a designated center $v$, depends
only on $S_v$, and takes both Boolean values on $L_v$.
\item For each input clause there are at most two vertices such
that the clause depends only on the union of their stars and holds
whenever their rows hold.
\end{enumerate}
In the second property the vertices may be chosen independently
of the designated centers. For instance a test on one edge can
be read from either endpoint.

\hl{Arity three}
Choose a subgroup $C\le G$ of order $p$, identified with the
additive group of $\F_p$. For existence, cyclic rotation acts on
the $|G|^{p-1}$ tuples of length $p$ with product the identity.
All orbits have size $p$ except the constant tuples with entry
$g$ satisfying $g^p=1$. The number of these tuples is divisible
by $p$. One is the identity tuple, so there is a nonidentity choice.
Use one coordinate per edge, with unary domain $C$, and impose
the ternary relation $L_v$ at each vertex. It is a translate of
a subgroup of $C^3$, hence a coset in $G^3$. A solution would
give $At=b$. Evaluate the edge coordinate by $t_e\in C$ and
fix one endpoint per edge as the common center of its bits and
their complements. Every value of the edge occurs
on a legal triple at that endpoint, and a legal triple satisfies
the entire direct encoding of the vertex constraint.

\hl{Arity two}
Let $P\le G$ be a noncyclic Sylow $p$-subgroup. There is an
epimorphism $\pi\colon P\to\F_p^2$ onto the additive group.
Indeed, for a maximal proper subgroup $M<P$, the action of $M$
on the left cosets $P/M$ has a number of fixed points divisible by
$p$, since $[P:M]$ and all nonsingleton orbit sizes are multiples
of $p$. The coset $M$ is fixed, so some coset $gM$ with $g\notin M$
is fixed as well. Thus $g$ normalizes $M$, and maximality gives
$M\mathrel{\trianglelefteq}P$. The quotient has order $p$ by
maximality, since a nontrivial finite $p$-group contains an
element of order $p$. There are two distinct maximal subgroups,
as otherwise any element outside the unique one would generate
$P$. The two quotient maps together are onto $\F_p^2$, since a
line projecting onto both coordinates would give equal kernels.

Use one coordinate $y_v$ per vertex with unary domain $P$.
For every edge $e=vw$ impose the relation
\begin{equation}\label{eq:lower-link}
 \bigl\{(g,g')\in P^2:
        T_{v,e}(\pi g)=T_{w,e}(\pi g')\bigr\}.
\end{equation}
The difference of the two affine functions has a surjective
linear part on $\F_p^2\times\F_p^2$. Composing that part with
$\pi\times\pi$ gives a homomorphism on $P^2$, and
\eqref{eq:lower-link} is one of its fibers. This is a coset in
$G^2$ even when $P$ is not normal in $G$. In any solution,
the triples $T_v(\pi y_v)$ would agree on every common edge,
again giving $At=b$.

Fix a set-theoretic section $s\colon\F_p^2\to P$ of $\pi$.
Evaluate $y_v$ by $s(t_{e_1},t_{e_2})$ for the first two edges
at $v$, even if the row fails. Each pair occurs on a legal
triple, so the range condition holds at center $v$. Whenever
the rows at $v,w$ hold, both sides of \eqref{eq:lower-link}
report $t_e$. Thus every forbidden-pair clause holds on these
two legal stars. In both presentations the domain and exactly-one
clauses hold identically. Each coordinate occurs in at most three
nonunary constraints, and the tables have constant size. Hence
$n=\Theta(m)$ and the direct formulas have $\Theta(m)$ bits and
literal occurrences, with bounded occurrence also for the bits.

\subsection{One restriction for all certificates}

In a formal monomial ignore constant-one factors under the
evaluation and set aside any monomial with a constant-zero factor.
Call the distinct designated centers of the remaining factors its
centers. The count ignores powers and allows both signs of a bit.
All restrictions below fix values of the source edges. They are
used only to evaluate the proof.

\begin{lemma}[Simultaneous restriction]\label{lem:lower-prune}
There is a constant $\lambda>0$ with the following property.
For each fixed $\eta>0$ there is a $\gamma>0$ such that for
all sufficiently large $m$ and any list of at most
$\exp(\gamma m)$ monomials one can fix some edge values to obtain
the following conclusions.
\begin{enumerate}
\item The free edges form a connected graph $H$ on at least
$3m/4$ vertices. Rows outside $H$ hold, and the residual rows
on $H$ have charges $c$ of total $1$.
\item For every $R\subseteq E(H)$ of size at most
$3\lfloor\lambda m\rfloor$, the graph $H-R$ has a component
$C_R$ containing more than $3|V(H)|/4$ vertices.
\item Each listed monomial is identically zero or depends on at
most $3\eta m$ free edges.
\end{enumerate}
Here $H-R$ deletes edges only, retaining all vertices.
\end{lemma}
\begin{proof}
Take $0<\delta<\min(1/4,h/32)$ and $0<\lambda<h/32$.
Mark each vertex of $Y$ independently with probability
$\theta=\delta/2$. Retain a mark at $v\in B_a$ if it is the
only mark in $B_a$ and all cycles indexed by neighbors of $a$
are unmarked. Write $I$ for the retained vertices. At each vertex
$v$ draw a uniform triple from $L_v$, independently across vertices
and of all marks. At each retained vertex fix all three edges
to that triple. By Lemma~\ref{lem:lower-cubic} the assignments
are consistent and $H=Y-I$ is connected. The retained rows hold.
Subtracting the contributions of the fixed edges from the other
charges gives total $1$, since each fixed edge has opposite
incidence signs and the removed rows are satisfied.

With probability at least $1/2$ there are at most $\delta m$
marks by Markov's inequality. Then $|V(H)|\ge 3m/4$. Any vertex
set in $H$ with size between $|V(H)|/4$ and $3|V(H)|/4$ has
both sides of size at least $3m/16$ in $Y$. Its cut in $H$ has
at least $(3h/16-3\delta)m>3\lambda m$ edges. If $H-R$ had
no component larger than $3|V(H)|/4$, a union of components
would have size in the indicated interval. Indeed, take a single
one in the interval if possible, and otherwise accumulate smaller
ones until reaching the lower endpoint. Its cut would be
contained in $R$, a contradiction.

Now fix a monomial with at least $\eta m$ centers. Select centers
greedily, discarding after each choice all those in cycles at
base-graph distance at most two from the chosen cycle. Each step
discards at most $B=2D(1+D^2)$ centers including the chosen one.
For each selected center take one nonconstant factor there.
The event that its mark is retained and its triple makes this
factor zero has probability at least
\[
         q=\theta(1-\theta)^{2D(D+1)-1}/p^2>0,
\]
since $|L_v|=p^2$ and the factor attains zero there. The events
are independent, as they use disjoint closed neighborhoods of
base vertices for the marks and independent choices of triples.
Any one of them forces the monomial to vanish for every
completion of the free edges. Its survival probability is at
most $(1-q)^{\eta m/B}$. Choose $0<\gamma<q\eta/B$.
A union bound gives probability less than $1/2$ that any of
the large monomials survives, for all large $m$. This estimate
was made before conditioning on the number of marks. Both
desired events can therefore hold together. Every other nonzero
monomial uses fewer than $\eta m$ stars.
\end{proof}

\subsection{A zero test for functions of few edges}

Fix an outcome of Lemma~\ref{lem:lower-prune}, set
$d=\lfloor\lambda m\rfloor$ and let $A_H$ be the incidence
matrix of $H$. For $R\subseteq R'$ of size at most $3d$ the
large components satisfy $C_{R'}\subseteq C_R$ by uniqueness.
For $u\in V(H)$ put
\[
    \mathcal T_u=\{t\in\F_p^{E(H)}: A_Ht=c-\mathbf e_u\},
\]
where $\mathbf e_u$ is the unit vector at $u$. The charges on
the right sum to zero. Thus $\mathcal T_u$ is nonempty, since
one can set the nontree edges to zero and solve along a spanning
tree from the leaves to the root. Only the row at $u$ fails
for the residual charges $c$.

\hl{Moving the defect}
For $|R|\le 3d$, let $U_R$ be the projection of $\mathcal T_u$
onto $R$ for any $u\in C_R$. This is independent of $u$.
Indeed, for $v\in C_R$ take a path from $u$ to $v$ avoiding $R$.
Add a signed unit flow on that path with incidence
$\mathbf e_u-\mathbf e_v$. This bijects $\mathcal T_u$ with
$\mathcal T_v$ while fixing every edge in $R$. Also, if
$R\subseteq R'$ and $|R'|\le3d$, then $U_{R'}$ projects exactly
onto $U_R$. Choose the same defect vertex in $C_{R'}$ for both.
Each $U_R$ is a nonempty affine space. For related component
criteria see~\cite[Lemmas~4.3--4.6]{BG}.

For any available field $K$ work in an extension $K'$ containing
a primitive $p$th root of unity $\omega$. Such an extension
exists since $X^p-1$ has distinct roots in characteristic
different from $p$. The characters
\[
    \chi_\alpha(t)=\omega^{\alpha\cdot t},
    \qquad \alpha,t\in\F_p^{E(H)}
\]
form a basis of the $K'$-valued functions. Indeed a nontrivial
character sums to zero by translation, and the order of the
additive group is invertible in $K'$. Write
\[
    R_j=\spn_{K'}\{\chi_\alpha:|\supp\alpha|\le j\}.
\]
A function of at most $j$ edges lies in $R_j$ by the same
basis argument on those edges. Sums in $R_j$ may depend on
many more edges. Products from $R_i$ and $R_j$ lie in $R_{i+j}$.

We spell out the character quotient
of~\cite[Lemma~6.2]{LiO} for these tables, keeping track of
multiplication by functions on several edges. Related single-field
and exchange arguments appear in~\cite[Lemma~8.3]{LiW}
and~\cite[Lemma~4.2]{LiM}, respectively.

\begin{lemma}[Local zero test]\label{lem:lower-zero}
There is a linear map $Q_K$ on $R_d$ with $Q_K(1)\ne 0$ and
the following two properties.
\begin{enumerate}
\item If $f\in R_i$, $g\in R_j$, $i+j\le d$ and $Q_K(f)=0$,
then $Q_K(fg)=0$.
\item If $f$ depends only on $R\subseteq E(H)$ with $|R|\le d$,
then, for any $u\in C_R$,
\begin{equation}\label{eq:lower-test}
          Q_K(f)=0
          \quad\Longleftrightarrow\quad
          f(t)=0\text{ for every }t\in\mathcal T_u .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
Group the indices of support size at most $d$ into classes
modulo $\operatorname{im} A_H^{\mathsf T}$. On $\mathcal T_u$,
two characters are proportional exactly when their indices
are in the same class. Indeed, $\mathcal T_u$ is a translate
of $\ker A_H$, whose annihilator is $\operatorname{im} A_H^{\mathsf T}$.
For indices $\alpha,\beta$ in one class, write $r_{\alpha\beta}$
for the constant ratio $\chi_\alpha/\chi_\beta$ on $U_R$,
where $R=\supp\alpha\cup\supp\beta$. This ratio can also be
computed on the table of any superset of $R$ with at most $3d$ edges.
For example, if $\alpha-\beta=A_H^{\mathsf T}w$, subtract a
constant from $w$ to make it zero on $C_R$. This is possible
since $w$ is constant along edges outside $R$. For $u\in C_R$,
\[
         r_{\alpha\beta}=\omega^{w\cdot(c-\mathbf e_u)}
                         =\omega^{w\cdot c}.
\]
For three indices in one class, use the union of their supports,
of size at most $3d$. Evaluating all ratios on that one table gives
$r_{\alpha\beta} r_{\beta\xi}=r_{\alpha\xi}$.

Choose a representative $\alpha_D$ of each class $D$ and let
$(v_D)_D$ be a basis of a vector space over $K'$. Define linearly
\[
           Q_K(\chi_\alpha)=r_{\alpha\alpha_D}v_D
                             \qquad(\alpha\in D).
\]
Thus $Q_K(1)\ne0$. Within each class the ratios of the coefficients
are exactly $r_{\alpha\beta}$.

For (i), multiply by $\chi_\tau$ with $|\supp\tau|\le j$. This
translates all indices of $f$ into the allowed range. Equivalence
is unchanged. For two equivalent indices $\alpha,\beta$ of $f$,
compute the ratios before and after translation on the table for
$\supp\alpha\cup\supp\beta\cup\supp\tau$, of size at most
$2i+j\le 2d$. The common factor cancels. Thus every cancellation
within a class persists, and linearity in $g$ proves (i).

For (ii), expand $f$ using only indices supported in $R$.
On $\mathcal T_u$ for $u\in C_R$, the coefficients within each
class combine with exactly the ratios used in $Q_K$. Distinct
classes restrict, up to scalars, to distinct characters of
$\ker A_H$. These are independent by orthogonality, since the
order of the kernel is a power of $p$. Thus vanishing on
$\mathcal T_u$ is equivalent to cancellation in every class.
\end{proof}

\subsection{Passing a clause from one field to another}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Take $\lambda$ from Lemma~\ref{lem:lower-prune} and choose
$0<\eta<\lambda/6$. For $k=\lceil 3\eta m\rceil$ and
$d=\lfloor\lambda m\rfloor$ we have $6\le k$ and $2k+3\le d$
for all large $m$. Let $\gamma$ be the corresponding exponent
in the lemma. Given a flat proof
of size less than $\exp(\gamma m/2)$, list all monomial
occurrences on its certificate lines and the falsity monomial
$P_C$ of each export, including the final $1$. The list has
length at most $\exp(\gamma m)$ for large $m$ by the size
convention. Apply the lemma once to this list. Write $\sigma$
for the evaluation on edge assignments followed by this
restriction, extended to polynomials over the field in use.

Every listed monomial now gives a Boolean function of at most
$k$ free edges, with the zero function allowed. Thus every line
$L$ satisfies $\sigma(L)\in R_k$. This uses the linear span
in the definition of $R_k$ and places no bound on the number
of characters in an expansion. Each symbol alone uses at most
three edges. We need no restriction estimate for the auxiliary
products below. The inclusion $R_i R_j\subseteq R_{i+j}$
controls the support of each Fourier term even when a whole
line depends on many edges.

First consider an input clause. Let $R$ be the residual edges
of the at most two stars specified for it in the construction.
Each of their vertices still in $H$ is isolated in $H-R$,
so none belongs to $C_R$. Choose $u\in C_R$. On every
$t\in\mathcal T_u$, restoring the fixed edges gives legal rows
at the specified vertices, including any outside $H$. The clause
therefore holds. By \eqref{eq:lower-test} its falsity monomial
maps to zero under $Q_K\sigma$ in every available field.

Inductively suppose this conclusion holds for all earlier
exports. For the next export $C$ with certificate over $K$,
put $g=\sigma(P_C)$. We show for each line $L$ of the certificate
that
\[
                        Q_K\bigl(g\sigma(L)\bigr)=0 .
\]
For input and earlier clause premises this follows from the
first part of Lemma~\ref{lem:lower-zero}, since their images and
$g$ lie in $R_k$. The Boolean and complement axioms vanish
pointwise. The equation for each temporary unit falsifying $C$
vanishes wherever $g=1$, hence its product with $g$ vanishes
everywhere. Linear combinations preserve the assertion. For a
multiplication by a symbol $z$, apply the same lemma to
$g\sigma(L)\in R_{2k}$ and $\sigma(z)\in R_3$. The allowance
$2k+3\le d$ covers this product before any cancellation.

The last line is $1$, giving $Q_K(g)=0$. Now $g$ itself is a
Boolean function on a single set $R$ of at most $k$ free edges.
By \eqref{eq:lower-test} it vanishes on $\mathcal T_u$ for
$u\in C_R$. This is a statement about the same set of edge
assignments and the same Boolean values in every field.
Applying \eqref{eq:lower-test} in each receiving field proves the
induction claim for $C$. Only the clause indicator needs to pass
between fields. The final empty clause would give $Q_K(1)=0$,
a contradiction. Since $m=\Theta(n)$, the claimed exponential
bound follows.
\end{proof}
\section{Consequences and scope}\label{sec:conclude}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The unary observation, Theorem~\ref{thm:binary} and
Proposition~\ref{prop:high} give \textup{(i)}$\Rightarrow$\textup{(ii)}
and the search argument gives the algorithm. A flat proof is a
one-node branching proof. If \textup{(i)} fails, take $G$ and $p$
as in the statement. Theorem~\ref{thm:lower} gives the required
family. A branching proof of size $s$ would yield a flat proof
of size at most $(2+N+s)^C$ for a fixed $C$ by
Lemma~\ref{lem:flatten}. Thus $(2+N+s)^C\ge\exp(cn)$ for some
$c>0$. Since $N=\Theta(n)$, we obtain $s=\exp(\Omega(n))$.
This proves \textup{(iii)}$\Rightarrow$\textup{(i)}.
\end{proof}

\begin{corollary}[One field]\label{cor:one}
For a fixed finite field $K$ of characteristic $q$,
all inconsistent instances have bounded-degree ordinary
$\PCR$ refutations over $K$ if and only if
$\req_r(\GG)\subseteq\{q\}$. Otherwise there are instances
requiring exponential size in ordinary $\PCR$ over $K$.
\end{corollary}
\begin{proof}
With one field, process the bounded certificates of
Theorem~\ref{thm:main} in order. For a target $C$, multiply
every line of its refutation by $P_C$. A premise already
derived can be multiplied by the factors one at a time.
A temporary unit times $P_C$ follows from the identity
$X\bar X=0$ on its bit, since $P_C$ contains the opposite
symbol. Linear combinations and multiplications replay with
the common multiplier. The resulting last line is $P_C$,
available in the same derivation. The degree increases by at most
the constant export width and a constant for the Boolean
identities. Conversely an ordinary refutation is a single empty
export. The lower bound applies, and constant degree would give
polynomial size by the linear-algebra search of
Section~\ref{sec:search}.
\end{proof}

\begin{example}[Reading a binary contradiction on four vertices]
Return to the Klein group $G=\F_2^2$. Give the vertices of
$K_4$ charges $(1,0,0,0)$. At vertex $v$ order the incident
edges by their other endpoints. The three values reported by
$(a_v,b_v)\in G$ are
\[
                  a_v,\qquad b_v,\qquad c_v+a_v+b_v ,
\]
where $c_v$ is the charge. Each edge equates the corresponding
two reports. For example, edge $14$ imposes
$1+a_1+b_1=a_4$, a coset in $G^2$. Adding the six equalities
over $\F_2$ makes each vertex contribute just $c_v$, giving
$1=0$. One can carry out this addition on the one-hot bits
in degree four. Put $s_v=\sum_{a\in G}X_{v,a}$. In the
at-least-one clause replace the four complement symbols by
$1-X_{v,a}$ one at a time. Every term of degree at least two
in the expansion contains a forbidden pair, giving $s_v=1$.

For an edge $vw$ let $h_v(a),h_w(b)$ be its two reports, and
put $H_v=\sum_a h_v(a)X_{v,a}$ and similarly for $H_w$.
To derive edge agreement, expand
\[
 H_v-H_w=H_v(1-s_w)-H_w(1-s_v)
          +\sum_{a,b}\bigl(h_v(a)-h_w(b)\bigr)X_{v,a}X_{w,b}.
\]
Every nonzero summand in the double sum comes from a forbidden
edge pair. The first two terms follow by multiplying the block
sum equations one indicator at a time. Hence $H_v-H_w=0$. Adding the six equations
over $\F_2$ gives $\sum_v c_v s_v=0$, contradicting $s_1=1$.
This finite calculation illustrates the encoding. The exponential
gap in other characteristics uses the growing graphs of
Section~\ref{sec:lower}.
\end{example}

\hl{Scope of the classification}
The binary language of $A_5$ admits bounded-degree
ordinary proofs in characteristic two. At arity three the class
requires the availability of three distinct characteristics.
This last assertion quantifies over the entire language. The
witness for a missing prime can depend on the prime.
The argument also uses the complete choice of relations.
In~\eqref{eq:lower-link} the projections onto the two group
coordinates are $P$, which can be a proper subgroup of $G$.
Consequently the same necessity argument does not classify the
language restricted to binary cosets with both projections equal
to $G$.

\Needspace{14\baselineskip}
\phantomsection\addcontentsline{toc}{section}{Funding}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\phantomsection\addcontentsline{toc}{section}{AI use declaration}
\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\phantomsection\end{document}